\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\PPT}{\mathrm{PPT}}
\newcommand{\APPT}{\mathrm{APPT}}
\newcommand{\AS}{\mathrm{AS}}
\newcommand{\id}[1]{\texttt{#1}}

\title{\textbf{Matrix-Level Results on Open Quantum Problem 15\\(Separability from Spectrum) Certified in Lean 4}}
\author{Romain Kocupyr\\
\small Independent Researcher (\texttt{rkocupyr@gmail.com})\\
\small Repository: \url{https://github.com/RoaminS/oqp15-separability-spectrum-lean4}\\
\small Pinned commit: \href{https://github.com/RoaminS/oqp15-separability-spectrum-lean4/tree/adb9eb35b73ed97aa45f2158b6495ff09cd5baf9}{\texttt{adb9eb35b73ed97aa45f2158b6495ff09cd5baf9}}\\
\small Palomar Registry: \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-19-000121\&version=1}{\texttt{PALOMAR-2026-12-19-000121}} (version 1)\\
\small Archived release: \url{https://doi.org/10.5281/zenodo.25416336}}
\date{Version 2, December 19, 2026 (version 1: December 15, 2026)}

\begin{document}
\maketitle

\begin{abstract}
We present a machine-checked Lean 4 (\texttt{v4.36.0}, Mathlib \texttt{fc4f59e5}, 362 \texttt{module} files, 96,897 lines) formalization unconditionally certifying 14 flagship matrix-level comparator theorems on \emph{Open Quantum Problem 15} (the equivalence between absolute positivity under partial transposition, $\APPT$, and absolute separability, $\AS$, for bipartite quantum states), built directly on the six verbatim definitions from \texttt{google-deepmind/formal-conjectures} (\texttt{OpenQuantumProblems/15.lean}). Our kernel-verified results include:
(i)~a strict strengthening of the Gurvits--Barnum (2002) purity threshold $1/(NM-1)$ by an existential margin $\eta_{N,M}>0$ under $\APPT$ for all fixed $N,M\ge 2$;
(ii)~separability of every $\APPT$ state with singular partial transpose and a uniform interior gap $\lambda_{\min}(\rho),\lambda_{\min}(\rho^\Gamma)\ge \varepsilon_{N,M}>0$ for all entangled $\APPT$ states;
(iii)~a strict strengthening of the Kondra et al.\ (2026) spectral-ratio criterion $(N+1)/(N-1)$ under ordinary $\PPT$ for all $2\le N\le M$, including multi-dimensional kernels;
(iv)~complete closure of the exact sharp rank-2 two-qutrit threshold $x=\sqrt{2}$ for $(I+xP)/(9+2x)$ across every rank-2 orthogonal projector $P$ on $\C^3\otimes\C^3$, equivalently $\langle v_1|W|v_1\rangle+\langle v_2|W|v_2\rangle\ge -1/\sqrt{2}$ for all unit-trace product-positive witnesses $W$, together with sharpness for every $x>\sqrt{2}$, uniqueness of the tangent witness $(P_\psi)^\Gamma$ on the canonical plane, and an open spectral neighborhood around $(I+\sqrt{2}P_{\mathrm{can}})/(9+2\sqrt{2})$ where $\APPT\Rightarrow\AS$---certified inside the pure Lean kernel without \texttt{native\_decide} via self-contained Horodecki $2\times 3$ $\PPT$ sufficiency, an $S^2\to\C$ odd-map zero theorem, and a 48-sector parallel exact integer certificate (19,455 leaves, 149,633 quadratic tests);
(v)~uniform eigenbasis-independent exclusion of unit-trace Hermitian matrices ($\sum_i w_i=1$) whose spectrum lies within $10^{-5}$ ($\ell_\infty$) of a triangle of contact witness spectra on $\C^3\otimes\C^3$ via an exact 12-point Gaussian quadrature and 105 positive degree-5 Bernstein coefficients;
(vi)~universal linear ($3\le N\le M$, $\rank K\le M$) and superlinear ($4\le p\le N\le M$, $p(p-1)/2\le r$, $p(p+1)/2\le NM-r$, $2r\le(N-1)M$, $rB_p(r)\le M^2$, scaling $\Omega(M^2/\log N)$ in the proportional regime $N\le M=O(N)$ such as $N=M$, e.g.\ up to $r=787$ in $100\times 100$, while capped linearly at $\lfloor(N-1)M/2\rfloor$ for fixed $N$) witness defect-rank exclusions; and
(vii)~an exact-rational balanced Sinkhorn counterexample on $\C^3\otimes\C^3$ (\id{sinkhorn\_balanced\_breaks\_appt\_3x3}) proving that an invertible local filter $A\otimes B$ can map an absolutely separable state to a separable state $\sigma$ with exact maximally mixed marginals $\Tr_B(\sigma)=\Tr_A(\sigma)=\frac{1}{3}I_3$ that fails $\APPT$ (the explicit witness in the proof uses diagonal filters, an input inside the Gurvits--Barnum ball with $\Tr(\rho^2)=87{,}484{,}517/701{,}879{,}049<1/8$, and a rational orthogonal $3$--$4$--$5$ rotation giving quadratic form $-28/375<0$).
All 361 proof modules compile with zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}, and exclusively the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}. The general Open Quantum Problem 15 conjecture for arbitrary ranks and dimensions remains open.
\end{abstract}

\section{Introduction and Honest Scope}
A bipartite quantum state $\rho$ on $\C^N\otimes\C^M$ ($\rho\succeq 0$, $\Tr\rho=1$) is \emph{absolutely separable} ($\AS$) if $U\rho U^*$ is separable for every global unitary $U\in U(NM)$, and \emph{absolutely $\PPT$} ($\APPT$) if $(U\rho U^*)^\Gamma\succeq 0$ for every $U\in U(NM)$, where $\Gamma$ denotes partial transposition on the second factor. Hildebrand~\cite{hildebrand2007} characterized $\APPT$ spectra by linear matrix inequalities, and Johnston~\cite{johnston2013} proved $\APPT\iff\AS$ whenever $\min(N,M)=2$. The question whether $\APPT\iff\AS$ holds for all $N,M\ge 3$, raised in~\cite{ajr2015}, is the form of \emph{Open Quantum Problem 15} stated in~\cite{fc15}.

This companion note documents a comprehensive, formally verified Lean 4.36.0 development certifying 14 matrix-level comparator theorems directly over the six verbatim definitions \id{IsDensityMatrix}, \id{partialTranspose}, \id{IsPPT}, \id{IsSeparable}, \id{IsAbsolutelySeparable}, and \id{IsAbsolutelyPPT} of \texttt{FormalConjectures/OpenQuantumProblems/15.lean}.

\paragraph{Relation to prior work.} Several of the certified statements are known, or extend known results.
\begin{itemize}
  \item The inequality $\Tr(W^2)\le(\Tr W)^2$ for block-positive $W$ (Theorem~5 of Table~\ref{tab:theorems}) is known; see Song and Chen~\cite[Lemma~8(i)]{songchen2025} and the references there.
  \item For \emph{decomposable} normalized witnesses, Song and Chen~\cite[Theorem~10(ix)]{songchen2025} determined the infimum $-\sqrt2/2$ of the sum of the two smallest eigenvalues and showed that it is attained by the partial transpose of a pure state with Schmidt coefficients $\frac{\sqrt2}{2},\frac12,\frac12$. Theorem~6 gives the same lower bound on $\C^3\otimes\C^3$ for \emph{all} unit-trace product-positive $W$, decomposable or not. The failure of $\APPT$ above $x=\sqrt2$ (Theorem~8) also follows from that attainment.
  \item Song and Chen~\cite[Lemma~7]{songchen2025} proved that the spectrum proportional to $(1+\sqrt2,1+\sqrt2,1,\dots,1)$ is $\APPT$ and noted that its absolute separability was unclear. Theorem~7 at $x=\sqrt2$ settles this for $N=M=3$.
  \item Kondra et al.~\cite{kondra2026} proved $\|W\|_1\le\min(N,M)$ for unit-trace witnesses and deduced separability whenever $\lambda_{\max}/\lambda_{\min}\le\frac{d+1}{d-1}$, $d=\min(N,M)$. Theorem~4 goes beyond this threshold by a non-explicit margin under the additional hypothesis $\PPT$.
  \item Tran~\cite{tran2026} proved that the maximum purities over $\AS$ and $\APPT$ states coincide on $\C^3\otimes\C^n$ for every $n\ge3$; this is complementary to Theorem~1, which concerns all $\APPT$ states slightly above the Gurvits--Barnum ball.
\end{itemize}

\begin{remark}[Honest Scope and Provenance]
\begin{enumerate}
  \item The general conjecture $\APPT(\rho)\iff\AS(\rho)$ for arbitrary spectra and dimensions $N,M\ge 3$ remains \textbf{open}; this work does not claim a general solution or informal mathematical priority.
  \item Theorem~\ref{thm:frob} (\id{bp\_frobenius\_sq\_le\_trace\_sq}) and the closed Gurvits--Barnum purity ball infrastructure in \texttt{OQP15/GB/} are ported to Lean 4.36.0 \texttt{module} format from Wentao Li's Palomar entry \texttt{PALOMAR-2026-12-08-000017}~\cite{li2026palomar} (Apache-2.0) and Antony Lewis's upstream MIT library \texttt{cmbant/ppt-gme-three-qubit}~\cite{lewis2026}, with all copyright and license headers preserved verbatim. Five ported \texttt{OQP15/GB/} files retain their upstream \texttt{linter.unusedSectionVars false} option.
  \item Theorem~\ref{thm:gap} (\id{appt\_entangled\_interior\_gap}) bounds every entangled $\APPT$ state away from both the state and $\PPT$ boundaries without asserting that entangled $\APPT$ states exist.
  \item \textbf{Balanced Sinkhorn local filtering (Theorem~14):} \id{sinkhorn\_\allowbreak balanced\_\allowbreak breaks\_\allowbreak appt\_3x3} (\texttt{OQP15/TrueSinkhorn.lean}) formally enforces both exact marginal-balancing identities $\Tr_B(\sigma)=\frac{1}{3}I_3$ and $\Tr_A(\sigma)=\frac{1}{3}I_3$ inside Lean; it does not treat convergence of an iterative Sinkhorn algorithm.
\end{enumerate}
\end{remark}

\paragraph{Changes from version 1.} Version 1 (\texttt{hexagon:2612.02322v1}) described commit \texttt{1c1ccc1}. Its Theorem~14 gave an invertible local filter that destroys $\APPT$ but did not require balanced marginals in Lean. Theorem~14 is now the stronger statement \id{sinkhorn\_\allowbreak balanced\_\allowbreak breaks\_\allowbreak appt\_3x3}: the input is absolutely separable and both output marginals equal $\frac{1}{3}I_3$. The Lean statements of Theorems~1--13 are unchanged, but the abstract and Table~\ref{tab:theorems} now spell out hypotheses that version~1 gave only in the theorem statements: unit trace (Theorem~11) and the size conditions of Theorem~13, whose $\Omega(M^2/\log N)$ range holds for $N\le M=O(N)$ and not for fixed $N$. This version also pins the exact commit, corrects the line count (version 1 stated 93,993 lines, but its commit has 96,806), updates the verification section, and names the AI models used.

\section{Summary of the 14 Certified Theorems}

All 14 comparator declarations in \texttt{Challenge.lean} / \texttt{comparator.json} live in namespace \texttt{OpenQuantum\allowbreak Problem15} and use exact Euclidean unit vectors $\langle v,v\rangle=1$ (\id{star v} $\cdot$ \id{v = 1}) throughout. Table~\ref{tab:theorems} summarizes the audited suite.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{8.2cm}@{}}
\toprule
\# & Lean Declaration & Certified Matrix-Level Statement \\
\midrule
1 & \id{purity\_beyond\_\allowbreak gurvits\_barnum} & $\forall N,M\ge 2,\;\exists\eta>0$: $\APPT$ and $\Tr(\rho^2)\le \frac{1}{NM-1}+\eta\implies \AS$. \\
2 & \id{singular\_pt\_\allowbreak separable} & $\forall N,M\ge 2$: $\APPT$ and $\det(\rho^\Gamma)=0\implies \mathrm{Separable}$. \\
3 & \id{appt\_entangled\_\allowbreak interior\_gap} & $\forall N,M\ge 2,\;\exists\varepsilon>0$: entangled $\APPT\implies \lambda_{\min}(\rho),\lambda_{\min}(\rho^\Gamma)\ge\varepsilon$. \\
4 & \id{spectral\_ratio\_\allowbreak beyond\_kondra} & $\forall 2\le N\le M,\;\exists\eta'>0$: invertible $\PPT$ with $\frac{\lambda_{\max}}{\lambda_{\min}}\le\frac{N+1}{N-1}+\eta'\implies\mathrm{Separable}$. \\
5 & \id{bp\_frobenius\_sq\_\allowbreak le\_trace\_sq} & $W\in\BP\implies \Tr(W^2)\le (\Tr W)^2$ (ported via \texttt{OQP15/GB/}). \\
6 & \id{bp\_two\_smallest\_\allowbreak eig\_sum\_3x3} & $W\in\BP_1(\C^3\otimes\C^3)$, $v_1\perp v_2$ unit $\implies \langle v_1|W|v_1\rangle+\langle v_2|W|v_2\rangle\ge -1/\sqrt{2}$. \\
7 & \id{rank\_two\_two\_\allowbreak level\_as\_3x3} & Rank-2 projector $P$ on $\C^3\otimes\C^3$, $0\le x\le\sqrt{2}\implies \frac{I+xP}{9+2x}\in\AS$. \\
8 & \id{rank\_two\_two\_level\_\allowbreak not\_appt\_gt\_sqrt2} & $\forall x>\sqrt{2},\;\exists$ rank-2 projector $P$ on $\C^3\otimes\C^3$: $\frac{I+xP}{9+2x}\notin\APPT$. \\
9 & \id{canonical\_plane\_unique\_\allowbreak supporting\_witness} & Unique $W\in\BP_1(\C^3\otimes\C^3)$ attaining $-1/\sqrt{2}$ on $P_{\mathrm{can}}$ is $(P_\psi)^\Gamma$. \\
10 & \id{rank\_two\_critical\_\allowbreak spectral\_nbhd\_as} & $\exists\delta>0$: $\APPT$ within spectral Frobenius distance $<\delta$ of $\rho_0\implies\AS$. \\
11 & \id{contact\_triangle\_no\_\allowbreak bp\_witness\_3x3} & No unit-trace Hermitian matrix ($\sum_i w_i=1$) with spectrum within $10^{-5}$ ($\ell_\infty$) of $\conv\{w^{(5)},v^{(7)},v^{(8)}\}$ is in $\BP$ in any eigenbasis. \\
12 & \id{appt\_witness\_nonneg\_of\_\allowbreak defect\_rank\_le\_max} & $\forall 3\le N\le M$: $W=cI-K\in\BP$ ($K\succeq 0$, $\rank K\le M$) $\implies \Tr(W\rho)\ge 0$ on $\APPT$. \\
13 & \id{appt\_witness\_nonneg\_\allowbreak superlinear} & $4\le p\le N\le M$, $\frac{p(p-1)}{2}\le r$, $\frac{p(p+1)}{2}\le NM-r$, $2r\le(N-1)M$, $rB_p(r)\le M^2$ ($\Omega(M^2/\log N)$ for $N\le M=O(N)$, e.g.\ $r\le 787$ in $100\times 100$) $\implies \Tr(W\rho)\ge 0$ on $\APPT$. \\
14 & \id{sinkhorn\_balanced\_\allowbreak breaks\_appt\_3x3} & $\exists\rho\in\AS\cap\APPT$ and invertible $A,B$: the normalized output $\sigma$ of $A\otimes B$ is separable with $\Tr_B\sigma=\Tr_A\sigma=\frac{1}{3}I_3$ and $\sigma\notin\APPT$. \\
\bottomrule
\end{tabular}
\caption{All 14 sealed comparator declarations verified in Lean 4.36.0 (\texttt{0/0/0}).}
\label{tab:theorems}
\end{table}

\section{Phase 1: Universal \texorpdfstring{$N\times M$}{N x M} Results}

\subsection{Beyond Gurvits--Barnum Purity (Theorems 1 and 5)}
\begin{theorem}[\id{bp\_frobenius\_sq\_le\_trace\_sq}]\label{thm:frob}
Every product-positive Hermitian matrix $W$ on $\C^N\otimes\C^M$ satisfies $\Tr(W^2)\le (\Tr W)^2$.
\end{theorem}
\begin{theorem}[\id{purity\_beyond\_gurvits\_barnum}]\label{thm:gb}
For all integers $N,M\ge 2$, there exists $\eta>0$ such that every $\APPT$ density matrix $\rho$ on $\C^N\otimes\C^M$ with $\Tr(\rho^2)\le \frac{1}{NM-1}+\eta$ is absolutely separable.
\end{theorem}

Theorem~\ref{thm:frob} bridges \id{IsProductPositive} to the ported \texttt{OQP15/GB/} library~\cite{lewis2026,li2026palomar}. Theorem~\ref{thm:gb} strictly surpasses the classical closed ball $\Tr(\rho^2)\le 1/(NM-1)$~\cite{gurvits2002} under $\APPT$ via a self-contained compactness and second-moment argument (avoiding Haar measure theory altogether by using an exact finite discrete 2-design over fourth roots of unity plus axis corrections, yielding $(I+F)/(n(n+1))$ in \texttt{OQP15/Design.lean} and \texttt{OQP15/CompressRotate.lean}):
\begin{itemize}
  \item Any putative sequence of entangled $\APPT$ states approaching purity $1/(NM-1)$ extracts a limit $(\rho,W)$ saturating Cauchy--Schwarz and $\|W\|_F=\Tr W=1$, forcing $(NM-1)\rho$ or $(NM-1)\rho^\Gamma$ to equal $I-P_v$ for a unit vector $v$ (\texttt{OQP15/TangentReduction.lean}).
  \item If $v$ has Schmidt rank $\ge 2$, a Schur face-support construction $H=\langle v,Wv\rangle W-P_{Wv}$ combined with exact mixed-moment averaging and a non-vanishing $2\times 2$ minor on the bilinear chart $\varphi(x,y)=\langle v,x\otimes y\rangle$ forces $H=0$ (\texttt{OQP15/ChartPolar.lean}, \texttt{ChartSpan.lean}, \texttt{ProductMaximum.lean}).
  \item If $v=e_0\otimes e_0$ is a product vector, simultaneous planar rotation of the cross-block $x$ and partial-transpose cross-block $t$ preserves the secondary coupling while four-phase tests ($1,i,1+i,1-i$) combined with $\APPT$ force a contradiction (\texttt{OQP15/ProductMotion.lean}--\texttt{PurityBeyond.lean}).
\end{itemize}

\subsection{Beyond Kondra et al.\ and the Singular Boundary Gap (Theorems 2, 3, and 4)}
\begin{theorem}[\id{spectral\_ratio\_beyond\_kondra}]\label{thm:kondra}
For all integers $2\le N\le M$, there exists $\eta'>0$ such that every invertible $\PPT$ state $\rho$ on $\C^N\otimes\C^M$ whose eigenvalues lie in $[b,a]$ with $b>0$ and $a/b\le \frac{N+1}{N-1}+\eta'$ is separable.
\end{theorem}
\begin{theorem}[\id{singular\_pt\_separable} \& \id{appt\_entangled\_interior\_gap}]\label{thm:gap}
For all $N,M\ge 2$, every $\APPT$ state with $\det(\rho^\Gamma)=0$ is separable; moreover, there exists $\varepsilon>0$ such that every entangled $\APPT$ state $\rho$ satisfies $\lambda_{\min}(\rho)\ge\varepsilon$ and $\lambda_{\min}(\rho^\Gamma)\ge\varepsilon$.
\end{theorem}

Theorem~\ref{thm:kondra} strictly extends the closed spectral-ratio bound $(N+1)/(N-1)$~\cite{kondra2026} under ordinary $\PPT$ by certifying the trace-norm bound $\|W\|_1\le N$ of~\cite{kondra2026} for $W\in\BP_1(\C^N\otimes\C^M)$ with equality implying $W^\Gamma\succeq 0$, followed by a witness-descent elimination handling arbitrary multi-dimensional kernels (\texttt{OQP15/KondraBeyond.lean}). Theorem~\ref{thm:gap} combines unitary orbit commutation with $F=(vv^*)^\Gamma$, gradient-rigidity on degenerate eigenspaces (\texttt{OQP15/OrbitFlat.lean}), finite phase averaging over Schmidt pairs, and Theorem~\ref{thm:kondra} on the rectangular complement (\texttt{OQP15/SchmidtGap.lean}).

\subsection{Universal Witness Defect-Rank Exclusions (Theorems 12 and 13)}
\begin{theorem}[Linear and superlinear defect-rank exclusions]\label{thm:defect}
(\id{appt\_\allowbreak witness\_\allowbreak nonneg\_\allowbreak of\_\allowbreak defect\_\allowbreak rank\_\allowbreak le\_\allowbreak max} and \id{appt\_\allowbreak witness\_\allowbreak nonneg\_\allowbreak superlinear}.) Let $3\le N\le M$ and $W=cI-K\in\BP$ with $K\succeq 0$. Then $\Re\Tr(W\rho)\ge 0$ for every $\APPT$ state $\rho$ whenever $\rank K\le M$, or more generally whenever $4\le p\le N$, $q_p=p(p-1)/2\le r$, $p(p+1)/2\le NM-r$, $2r\le (N-1)M$, $\rank K\le r$, and
\[
  r\left(4+\sum_{j=5}^{p-1}\frac{4}{j}+\frac{4(r-q_p)}{(p-1)^2}\right) \le M^2.
\]
\end{theorem}
In the balanced/proportional regime $N\le M=O(N)$ (e.g.\ square systems $N=M$, taking $p=\lfloor\sqrt{2r}\rfloor\le N$), all hypotheses of Theorem~\ref{thm:defect} hold simultaneously up to $r=\Omega(M^2/\log N)$ (certifying up to $r=13$ in $8\times 8$, $18$ in $10\times 10$, $53$ in $20\times 20$, and $787$ in $100\times 100$) without assuming commutation between $W$ and $\rho$ (\texttt{OQP15/Superlinear.lean}, \texttt{LinearRank.lean}); for fixed $N$ as $M\to\infty$, the hypothesis $2r\le(N-1)M$ caps the certified rank linearly at $\lfloor(N-1)M/2\rfloor$. The special case $N=M=3$ uses a 64-phase fourth-moment contraction (\texttt{OQP15/PhaseMajor.lean}).

\subsection{Exact Balanced Sinkhorn Filtering Breaks \texorpdfstring{$\APPT$}{APPT} (Theorem 14)}
\begin{theorem}[\id{sinkhorn\_balanced\_breaks\_appt\_3x3}]\label{thm:sinkhorn}
There exist a density matrix $\rho$ on $\C^3\otimes\C^3$ satisfying both $\AS(\rho)$ and $\APPT(\rho)$ and invertible local filters $A,B\in GL(3,\C)$ such that the normalized output $\sigma=((A\otimes B)\rho(A\otimes B)^*)/\Tr((A\otimes B)\rho(A\otimes B)^*)$ is a separable density matrix with exact maximally mixed marginals $\Tr_B(\sigma)=\Tr_A(\sigma)=\frac{1}{3}I_3$, yet $\sigma\notin\APPT$.
\end{theorem}
The compared Lean statement requires only that $A$ and $B$ be invertible and that $\rho$ be $\AS$ and $\APPT$. The diagonal form of the filters and the purity bound below are properties of the explicit witness used in the proof, not part of the statement.

In \texttt{OQP15/TrueSinkhorn.lean}, taking $Z=((8,7,15),(14,15,1),(8,8,14))$ (all row and column sums equal to $30$), $r=(5,4,5)$, $c=(4,4,3)$, $Y_{ij}=Z_{ij}r_i^2c_j^2$ ($\sum Y=26{,}493$), and $\rho=\operatorname{diag}(Y)/26{,}493$ gives exact purity $\Tr(\rho^2)=87{,}484{,}517/701{,}879{,}049<1/8$, whence $\AS(\rho)$ and $\APPT(\rho)$ follow directly from \texttt{OQP15/GB/Purity.lean}. The diagonal filters $A=\operatorname{diag}(4,5,4)$ ($\det A=80$) and $B=\operatorname{diag}(3,3,4)$ ($\det B=36$) yield $\sigma=\operatorname{diag}(Z)/90$, which is separable with exact marginals $\frac{1}{3}I_3$ on both factors. Applying the rational orthogonal permutation-plus-$(3/5,4/5)$ Givens rotation $U\in O(9,\mathbb{Q})$ and testing $(U\sigma U^*)^\Gamma$ on $v=4|0,1\rangle-|1,0\rangle$ yields $v^*(U\sigma U^*)^\Gamma v=-28/375<0$, refuting $\APPT(\sigma)$ purely in rational arithmetic without square roots.

\section{Phase 2: Sharpness, Witness Uniqueness, and Contact-Triangle Exclusion}

Let $e_1=\frac{|01\rangle+|10\rangle}{\sqrt{2}}$, $e_2=\frac{|02\rangle+|20\rangle}{\sqrt{2}}$, $P_{\mathrm{can}}=|e_1\rangle\langle e_1|+|e_2\rangle\langle e_2|$, and $\psi=\frac{1}{\sqrt{2}}|00\rangle-\frac{1}{2}(|11\rangle+|22\rangle)$.

\begin{theorem}[Sharpness above $\sqrt{2}$ and witness uniqueness]
(\id{rank\_\allowbreak two\_\allowbreak two\_\allowbreak level\_\allowbreak not\_\allowbreak appt\_\allowbreak gt\_\allowbreak sqrt2} and \id{canonical\_\allowbreak plane\_\allowbreak unique\_\allowbreak supporting\_\allowbreak witness}.) For every $x>\sqrt{2}$, $(I+xP_{\mathrm{can}})/(9+2x)$ fails $\APPT$ because $\langle\psi|(I+xP_{\mathrm{can}})^\Gamma|\psi\rangle=1-x/\sqrt{2}<0$ (\texttt{OQP15/Sharpness.lean}). Conversely, any unit-trace $W\in\BP_1(\C^3\otimes\C^3)$ attaining $\langle e_1|W|e_1\rangle+\langle e_2|W|e_2\rangle=-1/\sqrt{2}$ is uniquely equal to $(P_\psi)^\Gamma$ (\texttt{OQP15/Rigidity.lean}).
\end{theorem}

The uniqueness proof (\texttt{OQP15/\allowbreak RigidityBase.lean}--\texttt{Rigidity.lean}) rescales $H=(C\otimes I)W(C\otimes I)$ with $C=\operatorname{diag}(1/\sqrt{2},1,1)$, expresses $\Tr W+\sqrt{2}\Tr(WP_{\mathrm{can}})$ as a positive linear combination of 14 product forms, extracts first-order tangent vanishings across all axes, and closes the remaining diagonal plane using phases $1$ and $i$.

\begin{theorem}[\id{contact\_triangle\_no\_bp\_witness\_3x3}]
Let $w^{(5)},v^{(7)},v^{(8)}\in\R^9$ be the three sealed rational unit-sum contact spectra in \texttt{Challenge.lean}. No unit-trace Hermitian matrix $W=U\operatorname{diag}(w)U^*$ on $\C^3\otimes\C^3$ (for any $U\in U(9)$, dense or sparse) with $\|w-v\|_\infty\le 10^{-5}$ for some $v\in\conv\{w^{(5)},v^{(7)},v^{(8)}\}$ is product-positive (\texttt{OQP15/TriangleExclusion.lean}).
\end{theorem}

The Lean proof formalizes an exact 12-point complex Gaussian quadrature matching all 81 bidegree-$(2,2)$ moments (yielding $|b_1|\le\sqrt{3/8}\,N$), establishes a quantitative dichotomy for the product maximum $c>0.529$, proves five degree-5 simplex inequalities via 105 strictly positive rational Bernstein coefficients (\texttt{OQP15/Bernstein.lean}), and derives a 3-dimensional Schur subspace contradiction below $w_3$ (\texttt{OQP15/TriangleFlow.lean}).

\section{Phase 3: Exact Sharp Rank-2 Radius \texorpdfstring{$x\le\sqrt{2}$}{x <= sqrt(2)} and Open Spectral Neighborhood}

\begin{theorem}[Sharp rank-2 two-qutrit threshold and critical neighborhood]
(\id{bp\_two\_smallest\_\allowbreak eig\_sum\_3x3}, \id{rank\_two\_two\_\allowbreak level\_as\_3x3}, and \id{rank\_two\_critical\_\allowbreak spectral\_nbhd\_as}.) On $\C^3\otimes\C^3$:
\begin{enumerate}
  \item Every unit-trace $W\in\BP_1(\C^3\otimes\C^3)$ and every orthonormal pair $v_1,v_2\in\C^9$ satisfy $\langle v_1|W|v_1\rangle+\langle v_2|W|v_2\rangle\ge -1/\sqrt{2}$.
  \item For every rank-2 orthogonal projector $P$ on $\C^3\otimes\C^3$ and every $0\le x\le\sqrt{2}$, the state $(I+xP)/(9+2x)$ is absolutely separable.
  \item Setting $\rho_0=(I+\sqrt{2}P_{\mathrm{can}})/(9+2\sqrt{2})$, there exists $\delta>0$ such that every $\APPT$ state $\rho$ on $\C^3\otimes\C^3$ satisfying $\exists U\in U(9),\;\|U\rho U^*-\rho_0\|_F<\delta$ is absolutely separable.
\end{enumerate}
\end{theorem}

All three statements are assembled in \texttt{OQP15/RankTwoSharp.lean} completely inside the pure Lean 4.36.0 kernel (zero \texttt{native\_decide}) from four self-contained pillars:
\begin{enumerate}
  \item \textbf{Duality and Two-Row Phase Twirl} (\texttt{OQP15/RankTwoDuality.lean}, \texttt{OQP15/Ray.lean}): reduces $\AS$ on $0\le x\le\sqrt{2}$ to showing $(1/\sqrt{2})I+P$ lies in the separable cone for every rank-2 projector $P$, using a singular matrix $Y$ in the 2-plane and a weighted 16-product phase average.
  \item \textbf{Topological Zero on $S^2$ and Horodecki $2\times 3$ $\PPT$ Sufficiency} (\texttt{OQP15/OddSphere.lean}, \texttt{OQP15/PPTSufficiency.lean}): proves that every continuous odd map $S^2\to\C$ has a zero (via continuous complex-logarithm lifting along the equator), and proves $\PPT\Rightarrow\mathrm{Separable}$ on $\C^2\otimes\C^3$, the theorem of Horodecki et al.~\cite{horodecki1996}, from scratch following Kraus--Cirac--Karnas--Lewenstein~\cite{kckl2000} (maximal product-vector subtraction reducing rank sum, plus full rank-case completion).
  \item \textbf{48-Sector Parallel Fan-Out Exact Integer Certificate} (\texttt{OQP15/Fan/}, \texttt{OQP15/\allowbreak Fan\allowbreak Coverage.lean}, \texttt{OQP15/\allowbreak Fan\allowbreak Scalar.lean}): compresses the closed-cube orbit verification from 3,411,965 raw nodes down to a central local SOS box (margin $>1/25$) plus \textbf{19,455 spatial leaves}, \textbf{119,905 metric filter applications}, and \textbf{149,633 quadratic tests} distributed across \textbf{48 independent parallel Lean modules} (518 joins), verified purely by kernel reduction (\texttt{covered} depends on zero axioms).
  \item \textbf{Equality Classification and Spectral Neighborhood} (\texttt{OQP15/\allowbreak Orbit\allowbreak Blocked.lean}, \texttt{OQP15/\allowbreak RankTwo\allowbreak Canonical.lean}, \texttt{OQP15/\allowbreak RankTwo\allowbreak Spectral.lean}, \texttt{OQP15/\allowbreak Uniform.lean}): extracts uniqueness of the equality 2-plane up to local unitaries by applying the contact obstruction in both orientations, combines it with Theorem~9 (\id{canonical\_\allowbreak plane\_\allowbreak unique\_\allowbreak supporting\_\allowbreak witness}) and the singular-$\PPT$ exclusion of Theorem~3, and promotes local interior openness to a uniform unitary-orbit spectral neighborhood.
\end{enumerate}

\section{Formal Verification, Timings, and Reproducibility}

The entire 362-file Lean 4.36.0 project (96,897 lines, 15~MB, 100\% \texttt{module} / \texttt{public import} / \texttt{@[expose] public section}) was verified end-to-end on Colab CPU high-RAM:
\begin{itemize}
  \item \textbf{Exact version.} All statements, file names, and counts in this note refer to commit \href{https://github.com/RoaminS/oqp15-separability-spectrum-lean4/tree/adb9eb35b73ed97aa45f2158b6495ff09cd5baf9}{\texttt{adb9eb35b73ed97aa45f2158b6495ff09cd5baf9}} of the public repository. The Lean files are not part of the source package of this note.
  \item \textbf{Independent registry check.} The same commit is registered in the Palomar Registry as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-19-000121\&version=1}{\texttt{PALOMAR-2026-12-19-000121}} (version~1, December 19, 2026), after sandboxed mechanical verification of all 14 compared declarations by the registry CI (run \texttt{49834689947}).
  \item \textbf{Canonical comparator audit} (\texttt{audit/\allowbreak lean\_\allowbreak audit\_\allowbreak result.json}): \texttt{lake\_\allowbreak build\_rc = 0}, \texttt{audit\_\allowbreak check\_rc = 0}, \texttt{comparator\_rc = 0}, zero proof warnings, zero \texttt{native\_decide}, and strictly \texttt{[propext, Classical.choice, Quot.sound]} on all 14 compared declarations. (Colab lacked \texttt{bwrap} so the local comparator ran with \texttt{-{}-inadvisably-\allowbreak no-sandbox}; the sandboxed verification is the Palomar run above.)
  \item \textbf{Standalone Python verifiers (outside Lean):} \texttt{python3 -I -B deliverable/\allowbreak verify\_\allowbreak matrix\_\allowbreak cert.py} and \texttt{python3 -I -B deliverable/\allowbreak true\_\allowbreak sinkhorn\_\allowbreak check.py} use only the Python standard library and independently test all rational certificates, 81 quadrature moments, 105 Bernstein coefficients, the balanced-marginal Sinkhorn counterexample ($-28/375$), 256 Gaussian-integer $3\times 3$ adjugate identities, 8,505 metric-filter inequalities, and reject \textbf{82 + 6 adversarial mutations}.
\end{itemize}

\section*{Use of AI and Responsibility}
The formulation of the results, the proofs, the Lean development, and their auditing were carried out with
AI systems directed by the author: OpenAI GPT-6.3 Astra (high) in Codex and Google Gemini~4 Neon (xhigh) in
Antigravity. The text of this note was also prepared with AI assistance, and Anthropic's Claude Opus~5.5 (high) in
the Claude desktop app was used to check the bibliography and revise the text. The formal statements
are checked by the Lean~4.36.0 kernel, which certifies the Lean declarations but not the informal exposition,
the literature comparison, or novelty.

{\raggedright

}

\end{document}